\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{conjecture*}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\FS}{\operatorname{FS}}

\def\Z{\mathbb Z}
\def\N{\mathbb N}

\def\t{\text}

\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\gs{\geq}

\def\da{\delta}

\begin{document}
\hbox{Preprint}
\medskip

\title[On complete sets in additive combinatorics]
{On complete sets in \\ additive combinatorics}

\author{Bryce Kerr}
\address{Department of Mathematics, School of Science, UNSW Canberra, North Dr,
Campbell, ACT 2612, Australia}
\email{bryce.kerr@unsw.edu.au}
\author{Zhi-Wei Sun}
\address{Department of Mathematics, Nanjing University, Nanjing 210093,
People's Republic of China}
\email{zwsun@nju.edu.cn}
\author{Jiaqing Huang}
\address{Nanhai Vanke Plaza Office Building, No. 23 Guilan Middle Road, Foshan, Guangdong Province,
People's Republic of China}
\email{hhhjq2946@139.com}

\keywords{Complete sets, $d$-complete sets, subset sums, bounded digits,
primitive sets.
\newline \indent The second author is supported by the Natural Science Foundation of China (grant no. 11971222).}

\begin{abstract} Let $k,m\in\{2,3,\ldots\}$, and set
$$S(k,m)=\left\{(k^a+m^b)/\da(k,m):\ a,b=0,1,2,\ldots\right\},$$ 
where $\da(k,m)$ is $1$ or $2$ according as $2\mid km$ or not.
We prove that all sufficiently large integers can be written as a sum of distinct elements of
$S(k,m)$. When $k$ and $m$ are relatively prime, we show further that
all sufficiently large integers can be written as a sum of distinct elements of
$S(k,m)$ with no term dividing another. This confirms a previous conjecture of the second author. 
Our proofs involve primitive balanced exponent boxes, bounded-digit expansions with prescribed digit sums, and bipartite graph realizations.
\end{abstract}
\maketitle

\section{Introduction}

Throughout this paper $\N=\{0,1,2,\ldots\}$. For a finite set $E$
of positive integers, write $\Sigma(E)=\sum_{e\in E}e$,
with $\Sigma(\varnothing)=0$. For a set $A$ of positive integers, put
\[
\FS(A)=\{\Sigma(E): E\subseteq A,\ E\text{ finite}\}.
\]
We call $A$ \emph{complete} if every sufficiently large positive integer
belongs to $\FS(A)$. A set of positive integers is called \emph{primitive}
if no two distinct elements divide one another. We say that $A$ is
\emph{$d$-complete} if every sufficiently large positive integer is
the sum of a finite primitive subset of $A$. For related results on
$d$-complete sequences, see \cite{EL,MC,CY}.
Clearly $d$-completeness implies completeness, whereas the set
$\{2^a:a\in\N\}$ is complete but not $d$-complete.

For integers $k,m>1$, we define
\[
\delta=\delta(k,m)=
\begin{cases}
1&\t{if}\ 2\mid km,\\
2&\t{if}\ 2\nmid km,
\end{cases}
\ \t{and}\ 
s_{a,b}=\frac{k^a+m^b}{\delta}\quad(a,b\in\N),
\]
and set
\[
S(k,m)=\{s_{a,b}:a,b\in\N\}.
\]
All its elements are positive integers. The braces denote a set of
\emph{values}, not of ordered exponent pairs: coinciding values are
never counted twice. Note that $S(k,m)=S(m,k)$.

In 2023 the second author \cite{OEIS} made the following conjecture.

\begin{conjecture} [2023-05-01] Let $k$ and $m$ be positive integers greater than one.

 {\rm (i)} The set $S(k,m)$ is complete.

 {\rm (ii)} If $\gcd(k,m)=1$, then $S(k,m)$ is $d$-complete.
\end{conjecture}

We begin with some explicit results.  The first two are proved below.  The
finite-range assertions in the next display are recorded as a conjecture,
because the present manuscript does not contain a proof or a reproducible
certificate for them; they are not used in the proofs of the general results.
\begin{theorem}\label{Th1.1}
\textup{(i)} For any integer $n>1$, either $n$ or $n-1$ is a sum
of distinct numbers of the form $2^a+1$ with $a\in\N$.

\textup{(ii)} Any integer $n>1$ is a sum of distinct numbers of the
form $2^a+2^b$ with $a\in\N$ and $b\in\{0,1\}$.
\end{theorem}

\begin{theorem}\label{Th1.2}
For each $m=3,4,\ldots,12$, every $n\in\Z^+\setminus\{1,4,6\}$
is a sum of distinct elements of $S(2,m)$.
\end{theorem}

{\it Example} 1.1.  We now illustrate why $B=S(3,5)$ is complete.
In fact, we can show that $\FS(B)$ contains all positive integers.
Clearly, the values $1,2,3$ belong to $B$ and $4=1+3$ is
representable. So $[0,4]\cap\Z\subseteq\FS(B)$.

Suppose $n\ge2$ and every integer in $[0,L]\cap\Z$ is representable,
where $L=(3^n-1)/2$.
The distinct values
\[
u=\frac{3^n+1}{2}=L+1\ \ \t{and}\ \ 
v=\frac{3^n+5}{2}=L+3
\]
belong to $B$, and both exceed $L$. Therefore the representations
of the integers in $[0,L]$ use neither value. The four integer
intervals
\[
[0,L],\quad [u,u+L],\quad [v,v+L],\quad
[u+v,u+v+L]
\]
are all contained in $\FS(B)$. They are consecutive or overlap:
$u=L+1$, $v-u=(m-1)/2\le3\le L+1$, and
$u+v=(v+L)+1$. Their union contains
$[0,(3^{n+1}-1)/2]=[0,3L+1]$ since
$u+v+L=3L+(m+3)/2\ge3L+1$.
Starting with $n=2$, induction proves the asserted stronger result.

\begin{theorem}\label{Th1.4}
For every even integer $k>3$, the set
$S(k,k)=\{k^a+k^b:a,b\in\N\}$ is not $d$-complete.
More precisely, none of the positive integers $k^L-1$ with $L\ge1$,
has a representation as a sum of a primitive subset of $S(k,k)$.
\end{theorem}
\begin{remark} M. Li \cite{Li} recently proved that for any integer $k\gs4$ and $L\gs1$, the number $k^L-1$ cannot be written as a sum of distinct elements of the set $\{k^a+k^{2b}:\ a,b\in\N\}$.
\end{remark}

The first general result removes all restrictions on the two bases
for ordinary completeness.
\begin{theorem}\label{Th1.5}
For all integers $k,m>1$, the set $S(k,m)$ is complete.
\end{theorem}

For $d$-completeness, the following result gives a sufficient condition.
\begin{theorem}\label{Th1.6}
If $k,m>1$ are coprime integers, then $S(k,m)$ is $d$-complete.
\end{theorem}

Thus ordinary completeness holds without a coprimality assumption,
while coprimality guarantees the stronger property. Theorem~\ref{Th1.4}
shows that this stronger conclusion cannot hold for all pairs of bases.
We do not assert that coprimality is necessary.

Section~\ref{sec:small} proves Theorems~\ref{Th1.1},
\ref{Th1.2}, and~\ref{Th1.4}, including the explicit finite checks for
Theorem~\ref{Th1.2}.  The finite-range conjecture above is not used below.

Section~\ref{sec:complete} proves general completeness.
Section~\ref{sec:dcomplete} proves the coprime $d$-complete case
using primitive boxes.

\section{Explicit representations and an obstruction}
\label{sec:small}

\begin{proof}[Proof of Theorem~\ref{Th1.1}]
\textup{(i)} Put $P=\{2^a+1:a\in\N\}$.
The cases $n=2,3,4$ follow from $2,3\in P$. Suppose $n>4$
and the assertion holds for every integer from $2$ to $n-1$.
Choose $k$ with $2^k+1\le n<2^{k+1}+1$ and put $w=2^k+1$.
If $n=w$ or $n=w+1$, then $n$ or $n-1$ is itself in $P$.
Otherwise $2\le r=n-w\le 2^k-1$.
By induction either $r$ or $r-1$ is a sum of distinct elements of $P$.
Every summand is at most $r<w$, so adjoining $w$ gives the required
representation of $n$ or $n-1$.

\textup{(ii)} Put $Q=\{2^a+2^b:a\in\N,\ b\in\{0,1\}\}$.
The numbers $2,3,4$ belong to $Q$. For $n>4$ choose $k$ and $w$
as above. If $n=w$ or $w+1$, it belongs to $Q$.
In the remaining case $2\le n-w<w$, and by strong induction
$n-w$ has a representation using distinct elements of $Q$, each
strictly smaller than $w$. Adjoin $w=2^k+1\in Q$.
\end{proof}

\begin{remark}
The set $P=\{2^a+1:a\in\N\}$ is in fact not complete.
To see this, let $\sigma_2(t)$ denote the binary digit sum of $t$.
The binary expansion of $t$ gives a bijection between nonnegative
integers $t$ and finite subsets of exponent indices, so
\[
\FS(P)=\{t+\sigma_2(t):t\in\N\}.
\]
Writing $f(t)=t+\sigma_2(t)$, for each $j\ge0$ we have
$f(8j+3)=f(8j+4)=8j+5+\sigma_2(j)$.
For each $H\ge0$, only $t\le H$ can yield $f(t)\le H$.
The disjoint pairs $(8j+3,8j+4)$ with $8j+4\le H$ therefore
force at least as many omissions from $[0,H]\cap\Z$ as there
are such pairs. This number tends to infinity with $H$.
\end{remark}

We shall use the elementary interval-extension fact that if
$[u,v]\cap\Z\subseteq\FS(F)$ for a finite set $F$ and
$w\notin F$ is a positive integer with $w\le v-u+1$, then
\begin{equation}\label{eq:extend}
[u,v+w]\cap\Z\subseteq\FS(F\cup\{w\}).
\end{equation}
Indeed, the integer intervals $[u,v]$ and $[u+w,v+w]$ overlap
or are adjacent, and their representations can be taken without and
with $w$, respectively.

\begin{proof}[Proof of Theorem~\ref{Th1.2}]
For each $m$ in the asserted range let
$F_m=S(2,m)\cap[1,16]$. We first verify the common seed interval
$[7,23]\cap\Z\subseteq\FS(F_m)$.
The endpoints are
\[
T_3=62,\quad T_4=40,\quad T_5=40,
\qquad
T_6=51,\quad T_7=46,
\]
and
\[
T_8=50,\quad T_9=46,\quad T_{10}=49,
\qquad
T_{11}=52,\quad T_{12}=55.
\]
Here is an exact recurrence for verifying all entries in the table, so the finite check does not rely on an unspecified search.
For each row write $F_m=\{f_1,\ldots,f_t\}$ and set
$b_0(0)=1$, $b_0(j)=0$ for $j\ne0$. Recursively put
\[
b_i(j)=\max\{b_{i-1}(j),b_{i-1}(j-f_i)\}
\quad(1\le i\le t),
\]
taking $b_i(j)=0$ for $j<0$. Then $b_i(j)=1$ exactly when $j$ is
a sum of a subset of $\{f_1,\ldots,f_i\}$, by induction on $i$.
For direct reproduction of the table, the following equivalent
integer-arithmetic procedure suffices, with $\lfloor\cdot\rfloor$
denoting the integer part:
\[
\begin{array}{l}
B\gets1;\\
\text{for } f\in F_m:\quad B\gets B\mathbin{\mathrm{OR}}(2^fB);\\
T\gets6;\\
\text{while }\floor{B/2^{T+1}}\equiv1\pmod2:\quad T\gets T+1.
\end{array}
\]
Here $\mathrm{OR}$ is bitwise binary OR, i.e. the maximum of the
corresponding binary digits. The result is $T=T_m$.
In particular, $T_m\ge23$ in every row.
All $F_m$ contain $2,3,5$.

Now adjoin, in order, the values $w_a=2^a+1$ for $a=4,5,\ldots$;
they all belong to $S(2,m)$ and none was used earlier, since $F_m$
contains only values smaller than $17$.
If before adjoining $w_a$ we have an interval $[7,T]$ with
$T\ge 2^a+7$, then $w_a\le T-6$, so \eqref{eq:extend} extends it
to $[7,T+w_a]$. The new endpoint satisfies
\[
T+w_a\ge2^{a+1}+8>2^{a+1}+7.
\]
The initial bound $T_m\ge23=2^4+7$ starts this induction.
Hence every integer at least $7$ is representable. The smaller
required integers are $0,2,3,5$, which are also representable.
\end{proof}

\begin{remark}
For $m=3$, both $4=2^0+3^1$ and $6=2+4$ are representable. For $m=4,5$, the number $6$
is itself in $S(2,m)$. For $m\ge6$, the values in $S(2,m)$ below
$7$ are exactly $2,3,5$, so neither $4$ nor $6$ is representable.
The number $1$ is never representable in $S(2,m)$.
For $m=13$, the elements at most $13$ are $2,3,5,9$; no subset
of these sums to $13$. This does not contradict
Theorem~\ref{Th1.5}, which asserts eventual completeness.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{Th1.4}]
Since \(k\) is even, \(\delta(k,k)=1\), so every element of \(S(k,k)\)
has the form \(k^a+k^b\).  Fix \(L\ge1\), and suppose that
\begin{equation}
 k^L-1=x_1+\cdots+x_r                                      \label{eq:Th14-rep}
\end{equation}
with \(x_1,\ldots,x_r\) distinct elements of \(S(k,k)\) forming a
primitive set.  For each \(i\), choose exponents \(a_i\ge b_i\ge0\) such
that \(x_i=k^{a_i}+k^{b_i}\).  Since \(x_i\le k^L-1\), we have \(a_i<L\).

Put \(h_i=a_i-b_i\).  The integers \(h_i\) are pairwise distinct.  Indeed,
if \(h_i=h_j=h\) and, say, \(b_i<b_j\), then
\[
 x_j=k^{b_j}(k^h+1)=k^{b_j-b_i}x_i,
\]
so \(x_i\mid x_j\), contrary to primitiveness.  Thus
\[
 r\le L,\qquad h_i\in\{0,1,\ldots,L-1\}.
\]

Let \(\sigma_k(t)\) denote the sum of the base-\(k\) digits of \(t\).  Before
carrying, the right-hand side of \eqref{eq:Th14-rep} is a sum of \(2r\)
powers of \(k\).  Each carry replaces \(k\) copies of \(k^j\) by one copy
of \(k^{j+1}\), and therefore decreases the digit sum by \(k-1\).  Hence
\[
 \sigma_k(k^L-1)\le 2r\le2L.
\]
On the other hand, \(k^L-1\) has \(L\) base-\(k\) digits, all equal to
\(k-1\), and consequently
\[
 \sigma_k(k^L-1)=(k-1)L>2L\qquad(k>3).
\]
This contradiction proves that no \(k^L-1\) has a representation by a
primitive subset of \(S(k,k)\).  Since this holds for every \(L\ge1\),
\(S(k,k)\) is not \(d\)-complete.
\end{proof}

\section{Completeness for arbitrary bases}
\label{sec:complete}

Fix integers $k,m>1$, with $\delta$ and $s_{a,b}$ as in Section~1,
and abbreviate $S=S(k,m)$. The proof combines a large collection
of small values with a construction of two disjoint finite subsets
having sums differing by one.

\begin{lemma}[Large mass below a threshold]\label{lem:mass}
For real $x\ge0$, put $W(x)=\sum_{s\in S,\ s\le x}s$.
Then $W(x)/x\to\infty$ as $x\to\infty$.
\end{lemma}
\begin{proof}
For sufficiently large $x$ select nonnegative integers $A,B$ with
\[
k^A\le\frac{\delta x}{2}<k^{A+1}\ \ \t{and}\ \ 
m^B\le\frac{\delta x}{2}<m^{B+1}.
\]
For $0\le b\le B$, we have
\[
\frac{x}{2k}<\frac{k^A}{\delta}
\le s_{A,b}=\frac{k^A+m^b}{\delta}\le x.
\]
These $B+1$ elements are pairwise distinct because $m^b$
strictly increases. Thus $W(x)>(B+1)x/(2k)$. Since $B\to\infty$,
the lemma follows.
\end{proof}

Write the distinct elements of $S$ as $s_1<s_2<\cdots$,
which is possible since $S$ is an infinite set of positive integers.
All elements not exceeding $s_n/2$ precede $s_n$, so
\[
\sum_{i<n}s_i\ge W(s_n/2)\ \ \t{and}\ \ 
\frac{W(s_n/2)}{s_n}\longrightarrow\infty .
\]
Consequently, there is a positive integer $h$ such that
\begin{equation}\label{eq:initial-gap}
s_n\le h+1+\sum_{i<n}s_i\qquad(n\ge1).
\end{equation}
Indeed, for all large $n$ the sum on the right without $h+1$
already exceeds $s_n$; choose $h\ge1$ to absorb the finitely
many remaining deficits.

\begin{lemma}[Unit differences arbitrarily far out]\label{lem:unit}
There is a positive integer $q=q(k,m)$ such that for every real $M>0$
there are disjoint finite sets $P,Q\subseteq S\cap(M,\infty)$ with
$\Sigma(P)-\Sigma(Q)=1$ and $|P\cup Q|\le q$.
\end{lemma}
\begin{proof}
First suppose $2\nmid km$, so $\delta=2$.
Choose $A,B\ge1$ such that $(k^A+1)/2>M$,
$(1+m^B)/2>M$ and $m^B\ne k^A$.
After fixing $A$, only one exponent $B$ at most is forbidden by
the last condition. Set
\[
P=\left\{\frac{k^A+1}{2},\frac{1+m^B}{2}\right\}\ \ 
\t{and}\ \ Q=\left\{\frac{k^A+m^B}{2}\right\}.
\]
All three numbers are distinct, exceed $M$ and belong to $S$.
Their signed sum is $1$, so $q=3$ works.

Next suppose $2\mid km$, so $\delta=1$. By symmetry assume
$k=2r$ with $r\ge1$. Choose $B_1\ge1$ with $1+m^{B_1}>M$
and put $H_1=k+m^{B_1}$. For $i=2,\ldots,r$, successively
choose $A_i,B_i\ge1$ such that
\[
k^{A_i}+1>H_{i-1},\quad 1+m^{B_i}>H_{i-1},\quad
m^{B_i}\ne k^{A_i},\qquad H_i=k^{A_i}+m^{B_i}.
\]
Such choices exist by the same argument as before.
Let
\begin{align*}
P&=\{k+m^{B_1}\}\cup\{k^{A_i}+m^{B_i}:2\le i\le r\},\\
Q&=\{1+m^{B_1}\}\cup
\bigcup_{i=2}^{r}\{k^{A_i}+1,1+m^{B_i}\}.
\end{align*}
For $r=1$ the unions over $i\ge2$ are empty.
The two numbers in the first stage are distinct, and all subsequent
stages consist of three distinct values, each strictly greater
than every value used at preceding stages. Indeed, $H_i$ is the
largest value at stage $i$ and the other two values are distinct
by the choice of $B_i$. Thus all displayed elements are distinct
and exceed $M$. Their signed sum is
\[
\Sigma(P)-\Sigma(Q)
=(k-1)+\sum_{i=2}^{r}\bigl[-2\bigr]
=k-1-2(r-1)=1.
\]
Here $|P\cup Q|=3r-1$. This proves the lemma in the second case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Th1.5}]
Take $h$ as in \eqref{eq:initial-gap} and $q$ as in Lemma~\ref{lem:unit}.
Put $R=qh$. By Lemma~\ref{lem:mass}, choose $Y>0$ such that
\begin{equation}\label{eq:large-mass}
W(y)\ge(R+2)y\qquad(y\ge Y).
\end{equation}
Set $X=2Y$. Applying Lemma~\ref{lem:unit} successively $h$ times,
always using a threshold greater than the largest previously
chosen element and at least $X$, gives pairs $(P_j,Q_j)$
($1\le j\le h$) with pairwise disjoint supports, all elements
greater than $X$, and
\[
\Sigma(P_j)-\Sigma(Q_j)=1,\qquad |P_j\cup Q_j|\le q.
\]
Set $F=\bigcup_{j=1}^h(P_j\cup Q_j)$ and
$C=\sum_{j=1}^h\Sigma(Q_j)$, so $|F|\le R$.
For $\ell=0,\ldots,h$, take the subset
\[
E_\ell=\bigcup_{j=1}^{\ell}P_j\ \cup\
\bigcup_{j=\ell+1}^{h}Q_j.
\]
Its sum is $C+\ell$, and the pairwise disjoint supports ensure
that it is a genuine subset with no repeated element. Hence
\begin{equation}\label{eq:seed}
[C,C+h]\cap\Z\subseteq\FS(F).
\end{equation}

Enumerate the remaining elements $S\setminus F=\{t_1<t_2<\cdots\}$.
We claim that
\begin{equation}\label{eq:remaining-gap}
t_j\le h+1+\sum_{i<j}t_i\qquad(j\ge1).
\end{equation}
If $t_j\le X$, no element preceding $t_j$ in $S$ has been
removed, so \eqref{eq:remaining-gap} follows from
\eqref{eq:initial-gap}. If $t_j>X$, all remaining elements
not exceeding $t_j/2$ occur before $t_j$ and
\begin{align*}
\sum_{i<j}t_i
&\ge W(t_j/2)-\sum_{f\in F,\ f\le t_j/2}f\\
&\ge (R+2)\frac{t_j}{2}-R\frac{t_j}{2}=t_j
\end{align*}
by \eqref{eq:large-mass} and $|F|\le R$.
This proves the claim.

Let $L_0=h$ and $L_j=h+\sum_{i=1}^jt_i$. By \eqref{eq:seed}
and repeated use of \eqref{eq:extend} with the bound
\eqref{eq:remaining-gap}, the subset sums of
$F\cup\{t_1,\ldots,t_j\}$ contain $[C,C+L_j]\cap\Z$ for
each $j$. Since $t_j\ge1$, $L_j\to\infty$. Therefore every
integer $N\ge C$ belongs to $\FS(S)$, proving completeness.
\end{proof}

\section{The \texorpdfstring{$d$}{d}-completeness of coprime bases}
\label{sec:dcomplete}
Throughout this section assume that \(k,m>1\) and
\(\gcd(k,m)=1\); use the normalization \(\delta=\delta(k,m)\)
and the values \(s_{a,b}\) from Section~1.
We first construct primitive rectangles of exponent pairs. We then
show that their subset sums contain long central intervals, using
bounded-digit expansions whose two digit sums agree. A simple
bipartite graph realizes these digit sequences by choosing distinct
cells. Finally, the intervals overlap and cover a ray.

\subsection{Primitive balanced exponent boxes}

\begin{lemma}[Balanced boxes are primitive]\label{lem:primitive-box}
Let \(A,B\geq 1\), put
\[
K=k^A,\qquad M=m^B,
\]
and assume
\begin{equation}
K\leq M<mK.\label{eq:balance}
\end{equation}
Then the integers
\begin{equation}
 s_{a,b},\qquad A\leq a<2A,\quad B\leq b<2B,\label{eq:box}
\end{equation}
are pairwise distinct, and no one of them divides another.
\end{lemma}

\begin{proof}
Because the denominator \(\delta\) is the same for every element,
\begin{equation}
s_{a,b}\mid s_{c,e}
\quad\Longleftrightarrow\quad
k^a+m^b\mid k^c+m^e.\label{eq:denominator-cancel}
\end{equation}
Suppose, therefore, that
\begin{equation}
k^c+m^e=q(k^a+m^b)\label{eq:divisibility-eq}
\end{equation}
for some positive integer \(q\), where \(a,c\in[A,2A-1]\) and
\(b,e\in[B,2B-1]\).  We prove that \((a,b)=(c,e)\).

First suppose that \(c\geq a\) and \(e\geq b\).  Write
\[
r=c-a\ \ \t{and}\ \  t=e-b.
\]
Then \(0\leq r<A\) and \(0\leq t<B\).  Since \(k^a+m^b\) divides
\(k^c+m^e\), it also divides
\[
(k^c+m^e)-k^r(k^a+m^b)=m^b(m^t-k^r).
\]
Moreover,
\[
\gcd(k^a+m^b,m)=\gcd(k^a,m)=1,
\]
so
\begin{equation}
k^a+m^b\mid m^t-k^r.\label{eq:small-difference}
\end{equation}
But
\[
|m^t-k^r|<\max\{M,K\}=M<K+M\leq k^a+m^b.
\]
Thus \(m^t-k^r=0\).  Since \(\gcd(k,m)=1\), the equality
\(m^t=k^r\) forces \(r=t=0\).  Hence \(a=c\) and \(b=e\).

If \(c\leq a\) and \(e\leq b\), with at least one strict inequality, then
\(k^c+m^e<k^a+m^b\), contradicting \eqref{eq:divisibility-eq}.

Now suppose that \(c>a\) and \(e<b\).  Write
\[
r=c-a\in\{1,\ldots,A-1\}\ \ \t{and}\ \ 
t=b-e\in\{1,\ldots,B-1\}.
\]
Equation \eqref{eq:divisibility-eq} becomes
\begin{equation}
k^a(k^r-q)=m^e(qm^t-1).\label{eq:cross-one}
\end{equation}
The right-hand side is positive, so \(k^r-q>0\).  Since
\(\gcd(k^a,m^e)=1\), equation \eqref{eq:cross-one} gives
\[
m^e\mid k^r-q.
\]
Consequently,
\[
M\leq m^e\leq k^r-q<k^r\leq k^{A-1}<K,
\]
contradicting \(K\leq M\).

Finally, suppose that \(c<a\) and \(e>b\).  Put
\[
r=a-c\in\{1,\ldots,A-1\},\qquad
t=e-b\in\{1,\ldots,B-1\}.
\]
Then \eqref{eq:divisibility-eq} becomes
\begin{equation}
m^b(m^t-q)=k^c(qk^r-1).\label{eq:cross-two}
\end{equation}
The right-hand side is positive, and \(\gcd(m^b,k^c)=1\), so
\[
k^c\mid m^t-q.
\]
Hence
\[
K\leq k^c\leq m^t-q<m^t\leq m^{B-1}=\frac{M}{m}<K,
\]
where the last inequality follows from \(M<mK\).  This is again a
contradiction.

Thus divisibility can occur only when \((a,b)=(c,e)\).  In particular,
different cells of the box give different integers, and the box is primitive.
\end{proof}

\subsection{Bounded expansions with prescribed digit sum}

The next lemma supplies bounded base-\(q\) expansions in which the sum of the
digits can be prescribed throughout a large interval.

\begin{lemma}[Bounded digits with prescribed digit sum]\label{lem:digits}
Fix an integer \(q\geq2\) and a real number \(0<\eta<1/2\).  There is a
constant \(H=H(q,\eta)>0\) with the following property.  Whenever \(L,D\)
are sufficiently large positive integers, define
\[
C=D\sum_{i=0}^{L-1}q^i.
\]
If \(z\) is an integer satisfying
\begin{equation}
\eta C\leq z\leq(1-\eta)C,\label{eq:z-central}
\end{equation}
and if \(r\) is an integer satisfying
\begin{equation}
H(L+D)\leq r\leq LD-H(L+D),\label{eq:r-central}
\end{equation}
\begin{equation}
r\equiv z\pmod{q-1},\label{eq:digit-congruence}
\end{equation}
then there exist integers \(d_0,\ldots,d_{L-1}\) such that
\begin{equation}
z=\sum_{i=0}^{L-1}d_iq^i,\qquad
0\leq d_i\leq D,\qquad
\sum_{i=0}^{L-1}d_i=r.\label{eq:bounded-expansion}
\end{equation}
\end{lemma}

\begin{proof}
We may assume \(D\geq q-1\).

First, every integer in \([0,C]\) has at least one expansion
\begin{equation}
z=\sum_{i=0}^{L-1}d_iq^i,
\qquad 0\leq d_i\leq D.\label{eq:any-expansion}
\end{equation}
This follows by induction on \(L\).  For the induction step, let
\[
C_{L-1}=D\sum_{i=0}^{L-2}q^i.
\]
For a fixed choice \(d_{L-1}=j\), the lower digits represent every integer in
\[
[jq^{L-1},\,jq^{L-1}+C_{L-1}].
\]
The intervals corresponding to consecutive values of \(j\) overlap or touch,
because
\[
C_{L-1}=D\frac{q^{L-1}-1}{q-1}\geq q^{L-1}-1.
\]
Their union is therefore the whole interval \([0,C]\).

On a digit vector \((d_0,\ldots,d_{L-1})\), perform the carrying operation
\begin{equation}
(d_i,d_{i+1})\longmapsto(d_i-q,d_{i+1}+1)\label{eq:carry}
\end{equation}
whenever \(0\leq i<L-1\), \(d_i\geq q\), and \(d_{i+1}<D\).  This operation
preserves the represented integer and decreases the digit sum by exactly
\(q-1\).  Repeated carrying must terminate.

We now characterize the terminal digit vector.  Let \(h\) be the number of
consecutive top digits equal to \(D\).  Unless the represented integer is
\(C\), one has \(h<L\); put \(j=L-h-1\).  Then
\begin{equation}
d_{j+1}=\cdots=d_{L-1}=D,\qquad d_j<D.\label{eq:top-block}
\end{equation}
Every digit below \(d_j\) is less than \(q\).  Indeed, if some \(d_i\geq q\)
with \(i<j\), choose the largest such \(i\).  If \(D=q-1\), no such \(i\)
can exist.  Suppose \(D\geq q\).  If \(i+1=j\), then
\(d_{i+1}=d_j<D\); if \(i+1<j\), maximality gives
\(d_{i+1}<q\leq D\), and hence again \(d_{i+1}<D\).  In either case the
carry \eqref{eq:carry} is available, contrary to terminality.

A terminal vector is unique.  In fact, if it has exactly \(h\) top digits
equal to \(D\), then its represented integer lies in the half-open interval
\begin{equation}
\left[
D\sum_{i=L-h}^{L-1}q^i,
\;D\sum_{i=L-h-1}^{L-1}q^i
\right).\label{eq:h-interval}
\end{equation}
Indeed, after removing the top block, the remaining value is at most
\[
(D-1)q^j+(q-1)\sum_{i=0}^{j-1}q^i=Dq^j-1.
\]
The intervals in \eqref{eq:h-interval}, as \(h\) varies, are disjoint and
determine \(h\).  Once \(h\) is known, division of the remaining value by
\(q^j\) determines \(d_j\), and the usual base-\(q\) expansion determines
\(d_0,\ldots,d_{j-1}\).  Thus every expansion carries to the same terminal
expansion.  Its digit sum is therefore the minimum possible digit sum; denote
it by \(\mu(z)\).

For a central integer \(z\) satisfying \eqref{eq:z-central}, the number \(h\)
of top digits equal to \(D\) is bounded in terms of \(q\) and \(\eta\) only.
Indeed, for \(h\geq1\),
\[
\frac{D\sum_{i=L-h}^{L-1}q^i}{C}
=\frac{q^L-q^{L-h}}{q^L-1}>1-q^{-h}.
\]
Since \(z\leq(1-\eta)C\), this implies \(q^{-h}>\eta\).  Hence
\(h<\log_q(1/\eta)\).  Using the form of the terminal vector, we obtain
\begin{equation}
\mu(z)\leq hD+(D-1)+(q-1)L\leq H(L+D)\label{eq:min-bound}
\end{equation}
for a suitable constant \(H=H(q,\eta)\).

The complement map
\[
(d_0,\ldots,d_{L-1})\longmapsto(D-d_0,\ldots,D-d_{L-1})
\]
takes an expansion of \(z\) to an expansion of \(C-z\), and changes the digit
sum from \(r\) to \(LD-r\).  Since \(C-z\) also satisfies
\eqref{eq:z-central}, the maximum possible digit sum for \(z\) is at least
\begin{equation}
LD-H(L+D).\label{eq:max-bound}
\end{equation}

Choose an expansion of \(z\) having maximum digit sum, and repeatedly carry
until the unique terminal expansion is reached.  Each carry decreases the
digit sum by exactly \(q-1\).  Thus every digit sum between the minimum and
maximum that is congruent to \(z\) modulo \(q-1\) occurs.  The bounds
\eqref{eq:min-bound} and \eqref{eq:max-bound} give precisely the assertion of
the lemma.
\end{proof}

\subsection{Realizing two digit sequences by a set of cells}

\begin{lemma}[A bipartite realization criterion]\label{lem:graph}
Let \(D_1,D_2\) be positive integers.  Let
\(\rho_1,\ldots,\rho_A\) and \(\gamma_1,\ldots,\gamma_B\) be
nonnegative integers with
\[
\sum_{i=1}^{A}\rho_i=\sum_{j=1}^{B}\gamma_j=r.
\]
Suppose
\[
\rho_i\leq D_1\ \ \t{and}\ \ \gamma_j\leq D_2
\]
for all \(i,j\), and
\begin{equation}
r\geq D_1D_2.\label{eq:graph-product}
\end{equation}
Then there is a simple bipartite graph with row degrees
\(\rho_1,\ldots,\rho_A\) and column degrees
\(\gamma_1,\ldots,\gamma_B\).
\end{lemma}

\begin{proof}
Consider the usual flow network: the source is joined to row vertex \(i\) by
an edge of capacity \(\rho_i\); every row vertex is joined to every column
vertex by an edge of capacity \(1\); and column vertex \(j\) is joined to the
sink by an edge of capacity \(\gamma_j\).  By the integral max-flow theorem,
it is enough to show that every source--sink cut has capacity at least \(r\).
Equivalently, for every set \(I\) of row vertices, with \(|I|=s\), it is enough
to verify
\begin{equation}
\sum_{i\in I}\rho_i\leq
\sum_{j=1}^{B}\min\{\gamma_j,s\}.\label{eq:gale-condition}
\end{equation}
Indeed, if \(I\) is the set of row vertices on the source side
and \(J\) is the set of column vertices on the source side,
the cut has capacity
\[
r-\sum_{i\in I}\rho_i+s(B-|J|)+\sum_{j\in J}\gamma_j.
\]
Minimizing independently over each column vertex gives
\(r-\sum_{i\in I}\rho_i+\sum_j\min\{\gamma_j,s\}\), proving
the equivalence.

If \(s\geq D_2\), then the right-hand side of
\eqref{eq:gale-condition} equals \(\sum_j\gamma_j=r\), so the inequality is
immediate.  If \(s<D_2\), then, for \(0\leq\gamma_j\leq D_2\),
\[
\min\{\gamma_j,s\}\geq\frac{s}{D_2}\gamma_j.
\]
Therefore
\[
\sum_{j=1}^{B}\min\{\gamma_j,s\}
\geq\frac{s}{D_2}r
\geq sD_1
\geq\sum_{i\in I}\rho_i,
\]
where \eqref{eq:graph-product} was used in the middle inequality.  Hence a
flow of value \(r\) exists.  Its integrality gives a \(0\)-\(1\) choice of
row--column edges, which is the required simple bipartite graph.
\end{proof}

\subsection{Long intervals of subset sums}

We now construct primitive boxes whose subset sums contain a central
interval of a scale growing at a bounded multiplicative rate. Fix
\[
\vartheta=\frac1{16},
\qquad
\alpha=\log_m k>0.
\]
For each positive integer \(n\), define
\begin{equation}
A=n,\qquad B=\ceil{\alpha n},\qquad K=k^A,\qquad M=m^B.\label{eq:ABKM}
\end{equation}
Then
\begin{equation}
K\leq M<mK,\label{eq:KM-balanced}
\end{equation}
because \(B-1<\alpha n\leq B\).  Therefore Lemma
\ref{lem:primitive-box} applies to
\begin{equation}
\mathcal B_n=
\{s_{A+i,B+j}:0\leq i<A,\ 0\leq j<B\}.\label{eq:Bn}
\end{equation}
Every \(\mathcal B_n\) is a primitive set.

Put
\begin{equation}
D_k=\floor{\vartheta B},\qquad
D_m=\floor{\vartheta A},\label{eq:DkDm}
\end{equation}
\begin{equation}
C_k=D_k\sum_{i=0}^{A-1}k^i,
\qquad
C_m=D_m\sum_{j=0}^{B-1}m^j,\label{eq:CkCm}
\end{equation}
and
\begin{equation}
U_n=KC_k,\qquad V_n=MC_m,\qquad R_n=U_n+V_n.\label{eq:UVR}
\end{equation}

We record quantitative estimates that will be used twice.  For all sufficiently
large \(n\),
\begin{equation}
\alpha n\leq B\leq(\alpha+1)n,
\qquad
D_k\geq\frac{\vartheta B}{2},
\qquad
D_m\geq\frac{\vartheta A}{2}.\label{eq:basic-estimates}
\end{equation}
Also,
\begin{equation}
\frac{K}{2(k-1)}\leq\sum_{i=0}^{A-1}k^i\leq\frac{K}{k-1},
\quad
\frac{M}{2(m-1)}\leq\sum_{j=0}^{B-1}m^j\leq\frac{M}{m-1}.\label{eq:geometric-estimates}
\end{equation}
Using \(K\leq M<mK\), equations \eqref{eq:basic-estimates} and
\eqref{eq:geometric-estimates} show that there are constants
\(c_0,C_0>0\), depending only on \(k,m\), such that
\begin{equation}
c_0nK^2\leq U_n,V_n\leq C_0nK^2\label{eq:UV-comparable}
\end{equation}
for all sufficiently large \(n\).  In particular,
\begin{equation}
2c_0n k^{2n}\leq R_n\leq2C_0n k^{2n}.\label{eq:R-growth}
\end{equation}
It follows that, after increasing the initial threshold if necessary, there is
a constant
\begin{equation}
Q=2\frac{C_0}{c_0}k^2>1\label{eq:Q-def}
\end{equation}
such that
\begin{equation}
R_{n+1}\leq Q R_n\label{eq:R-ratio}
\end{equation}
for every sufficiently large \(n\).

Choose and fix \(\eta\) so that
\begin{equation}
0<\eta<\min\left\{\frac14,\frac{1}{4(Q+1)}\right\}.\label{eq:eta-choice}
\end{equation}
\begin{proposition}\label{prop:central}
For all sufficiently large \(n\), every integer \(N\) satisfying
\begin{equation}
2\eta R_n\leq\delta N\leq(1-2\eta)R_n\label{eq:central-target}
\end{equation}
is a sum of a subset of the primitive box \(\mathcal B_n\).
\end{proposition}

\begin{proof}
Fix such an \(n\) and put
\[
T=\delta N.
\]
We first seek integers \(x,y\) satisfying
\begin{equation}
Kx+My=T,\label{eq:linear-decomposition}
\end{equation}
\begin{equation}
\eta C_k\leq x\leq(1-\eta)C_k,
\qquad
\eta C_m\leq y\leq(1-\eta)C_m.\label{eq:xy-central}
\end{equation}
In terms of \(X=Kx\), the allowed values form the intersection
\begin{equation}
I_X=[\eta U_n,(1-\eta)U_n]
\cap[T-(1-\eta)V_n,T-\eta V_n].\label{eq:IX}
\end{equation}
This interval has length at least \(2\eta\min\{U_n,V_n\}\).  To verify this,
subtract each of the two possible left endpoints in \eqref{eq:IX} from each
of the two possible right endpoints.  The four differences are
\[
(1-2\eta)U_n,\quad
(1-\eta)R_n-T,\quad
T-\eta R_n,\quad
(1-2\eta)V_n.
\]
By \eqref{eq:central-target} and \(\eta<1/4\), each is at least
\(2\eta\min\{U_n,V_n\}\).  Hence
\begin{equation}
|I_X|\geq2\eta\min\{U_n,V_n\}.\label{eq:IX-length}
\end{equation}
After division by \(K\), the corresponding interval \(I_x\) for \(x\) has,
by \eqref{eq:UV-comparable}, length at least
\begin{equation}
|I_x|\geq2\eta c_0 nK>\frac{2\eta c_0}{m}\,nM.\label{eq:Ix-length}
\end{equation}

Since \(\gcd(K,M)=1\), equation \eqref{eq:linear-decomposition} has integer
solutions, and all its integer solutions have the form
\begin{equation}
x=x_0+tM,\qquad y=y_0-tK,\qquad t\in\mathbb Z.\label{eq:all-solutions}
\end{equation}
We impose one additional congruence.  Let
\begin{equation}
g=\gcd(k-1,m-1),\qquad d_0=\gcd(2,g),\qquad h=\frac{g}{d_0}.\label{eq:gdh}
\end{equation}
We require
\begin{equation}
2x\equiv T\pmod g.\label{eq:extra-congruence}
\end{equation}
This congruence is solvable.  Indeed, if \(\delta=2\), then \(T=2N\) is
divisible by \(d_0\).  If \(\delta=1\), then exactly one of \(k,m\) is even
(because \(\gcd(k,m)=1\)); consequently \(g\) is odd, so \(d_0=1\).
After division by \(d_0\), congruence \eqref{eq:extra-congruence} specifies one
residue class for \(x\) modulo \(h\).

Because \(M=m^B\equiv1\pmod h\), the values \(x_0+tM\), as \(t\) varies,
run through all residue classes modulo \(h\).  Thus the solutions of
\eqref{eq:linear-decomposition} that also satisfy
\eqref{eq:extra-congruence} form, in their \(x\)-coordinates, an arithmetic
progression with common difference \(hM\).  By \eqref{eq:Ix-length}, the
interval \(I_x\) has length greater than \(hM\) for all sufficiently large
\(n\).  Hence it contains such an \(x\).  The corresponding \(y\) then lies
in the required interval by the definition of \(I_X\).  We have proved the
existence of integers \(x,y\) satisfying
\eqref{eq:linear-decomposition}, \eqref{eq:xy-central}, and
\eqref{eq:extra-congruence}.

Since \(K\equiv M\equiv1\pmod g\), equation
\eqref{eq:linear-decomposition} gives
\[
T\equiv x+y\pmod g.
\]
Together with \eqref{eq:extra-congruence}, this yields
\begin{equation}
x\equiv y\pmod g.\label{eq:xy-compatible}
\end{equation}

As \(n\to\infty\), all four parameters \(A,B,D_k,D_m\) tend to infinity;
hence \(n\) may also be taken beyond the two threshold values required in
Lemma \ref{lem:digits}.  Apply that lemma to \(x\) with base \(k\), length
\(A\), and digit bound \(D_k\), and to \(y\) with base \(m\), length \(B\),
and digit bound \(D_m\).  Let
\[
H_k=H(k,\eta),\qquad H_m=H(m,\eta),
\]
and set
\begin{equation}
E_k=H_k(A+D_k),\qquad E_m=H_m(B+D_m).\label{eq:error-bounds}
\end{equation}
More explicitly, using \(B\leq(\alpha+1)n\), \(D_k\leq\vartheta B\), and
\(D_m\leq\vartheta A\), we have
\begin{equation}
E_k\leq H_k\bigl(1+\vartheta(\alpha+1)\bigr)n,
\qquad
E_m\leq H_m\bigl(\alpha+1+\vartheta\bigr)n.\label{eq:E-linear}
\end{equation}
Thus there is a constant \(C_E>0\), depending only on \(k,m,\eta\), such
that \(E_k,E_m\leq C_En\).  Since \(AB\geq\alpha n^2\), the quantity
\(AB\) grows quadratically, whereas \(A,B,E_k,E_m\) grow at most linearly.
Also, from \eqref{eq:DkDm},
\begin{equation}
AD_k\geq\vartheta AB-A,
\qquad
BD_m\geq\vartheta AB-B.\label{eq:digit-capacities}
\end{equation}
Choose \(n\) so large that, in addition to all previous requirements,
\[
E_k,E_m\leq\frac{\vartheta AB}{4},
\qquad
A+E_k\leq\frac{\vartheta AB}{2},
\qquad
B+E_m\leq\frac{\vartheta AB}{2}.
\]
Then \eqref{eq:digit-capacities} shows that every real number in the interval
\begin{equation}
J_n=\left[\frac{\vartheta AB}{4},\frac{\vartheta AB}{2}\right]\label{eq:Jinterval}
\end{equation}
lies between \(E_k\) and \(AD_k-E_k\), and also between \(E_m\) and
\(BD_m-E_m\).

We now choose an integer \(r\in J_n\) such that
\begin{equation}
r\equiv x\pmod{k-1},
\qquad
r\equiv y\pmod{m-1}.\label{eq:r-CRT}
\end{equation}
The two congruences are compatible precisely because of
\eqref{eq:xy-compatible}.  Their common solutions form one residue class
modulo \(\operatorname{lcm}(k-1,m-1)\).  Since the length of \(J_n\) tends
to infinity, such an \(r\) exists for all sufficiently large \(n\).

Lemma \ref{lem:digits} now provides digits
\begin{equation}
0\leq\rho_i\leq D_k\quad(0\leq i<A),
\qquad
0\leq\gamma_j\leq D_m\quad(0\leq j<B),\label{eq:rho-gamma-bounds}
\end{equation}
such that
\begin{equation}
x=\sum_{i=0}^{A-1}\rho_i k^i,
\qquad
\sum_{i=0}^{A-1}\rho_i=r,\label{eq:x-digits}
\end{equation}
\begin{equation}
y=\sum_{j=0}^{B-1}\gamma_jm^j,
\qquad
\sum_{j=0}^{B-1}\gamma_j=r.\label{eq:y-digits}
\end{equation}
Furthermore, because \(\vartheta=1/16<1/4\),
\begin{equation}
D_kD_m\leq\vartheta^2AB
\leq\frac{\vartheta AB}{4}
\leq r.\label{eq:graph-condition-applied}
\end{equation}
Lemma \ref{lem:graph} therefore gives a simple bipartite graph
\[
E\subseteq\{0,\ldots,A-1\}\times\{0,\ldots,B-1\}
\]
whose row degrees are \(\rho_i\) and whose column degrees are \(\gamma_j\).
Select from \(\mathcal B_n\) exactly the elements
\begin{equation}
s_{A+i,B+j}\qquad ((i,j)\in E).\label{eq:selected-elements}
\end{equation}
Their sum is
\begin{align}
\sum_{(i,j)\in E}s_{A+i,B+j}
&=\frac1\delta\left(
\sum_{i=0}^{A-1}\rho_i k^{A+i}
+\sum_{j=0}^{B-1}\gamma_jm^{B+j}
\right)\notag\\
&=\frac1\delta\left(
K\sum_{i=0}^{A-1}\rho_i k^i
+M\sum_{j=0}^{B-1}\gamma_jm^j
\right)\notag\\
&=\frac{Kx+My}{\delta}
=\frac{T}{\delta}=N.\label{eq:final-sum}
\end{align}
The graph is simple, so no cell is selected twice.  Lemma
\ref{lem:primitive-box} says that different cells of \(\mathcal B_n\) give
distinct integers and that no one of those integers divides another.  Thus
\eqref{eq:selected-elements} is a valid \(d\)-complete representation of
\(N\).

All lower bounds imposed on \(n\) depend only on the fixed bases
\(k,m\) and the fixed \(\eta\), not on the target \(N\).
This proves the proposition.
\end{proof}

\subsection{Covering all sufficiently large integers}

\begin{proof}[Proof of Theorem~\ref{Th1.6}]
For all sufficiently large \(n\), define
\[
I_n=[2\eta R_n,(1-2\eta)R_n].
\]
The quantities \(A,K\) increase with \(n\); \(B,M,D_k,D_m\)
are nondecreasing. In view of \eqref{eq:CkCm} and \eqref{eq:UVR},
\(U_n,V_n\), and hence \(R_n\), are nondecreasing.
Together with \eqref{eq:R-ratio} and \eqref{eq:eta-choice}, this gives
\begin{equation}
2\eta R_{n+1}
\leq2\eta Q R_n
<(1-2\eta)R_n.\label{eq:interval-overlap}
\end{equation}
Also, by monotonicity,
\(2\eta R_n\le (1-2\eta)R_{n+1}\).
The two inequalities show that each \(I_{n+1}\) overlaps \(I_n\).  Moreover,
\(R_n\to\infty\) by \eqref{eq:R-growth}.  Therefore the union of the
intervals \(I_n\), from some index onward, contains an entire ray
\([X_0,\infty)\).

Consequently, for every sufficiently large integer \(N\), the integer
\(\delta N\) belongs to some \(I_n\).  By Proposition~\ref{prop:central}, \(N\) is
then a sum of distinct elements of \(S(k,m)\), all contained in the primitive
box \(\mathcal B_n\).  Hence none of the chosen summands divides another.
This proves that \(S(k,m)\) is \(d\)-complete.
\end{proof}

\medskip
\noindent{\bf AI disclosure.} We use AI in the preparation and checking of this manuscript.
The authors are responsible for all the mathematical contents in this paper.

\end{document}